\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{004}
\newcommand{\PLversion}{2.0.6}
\DeclareMathSizes{10}{10}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Five-Point Reflection Growth and a Uniform Prime Cutoff for Critical Restricted Sumsets},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Sharp five-point reflection bounds and a uniform prime cutoff for restricted sumsets.},
  pdfkeywords={restricted sumsets, critical pairs, sums of dilates, rectification, MSC 11B13, 11B30}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\rsum}{\mathbin{\widehat{+}}}
\newcommand{\R}{\mathcal R}
\title{Five-Point Reflection Growth and a Uniform\\Prime Cutoff for Critical Restricted Sumsets}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
For a five-element subset \(B\) of a prime cyclic group with no
nontrivial three-term arithmetic progression, the set of values \(2b-c\)
has at least \(16\) elements, and at least \(17\) when the prime is
at least \(19\). Both bounds are sharp over their respective ranges.
The reflection bound gives an independent exclusion of ordinary sumset
size \(p-1\) for critical pairs with \(|B|=5\) under the size condition
of Li, Long and Liang. Zhang and Li's earlier classification implies
the endpoint exclusion for distinct pairs in the stated size range.
For \(|B|\ge5\) we obtain a prime cutoff independent of \(|B|\)
by combining triangle removal with an integer reflection bound.
The proofs include a finite check and an affine collision certificate
for the five-point case. The accompanying Lean development verifies
the results.
\end{abstract}
\PLsubjects{restricted sumsets, critical pairs, sums of dilates, rectification}{11B13, 11B30}

\section{The upper endpoint and the five-point bound}

The restricted sumset \(A\rsum B\) consists of the sums \(a+b\) with
\(a\in A\), \(b\in B\), and \(a\ne b\). Write \(k=|A|\) and
\(\ell=|B|\). For nonempty sets of unequal sizes,
Alon, Nathanson and Ruzsa proved the lower bound
\(\min\{p,|A|+|B|-2\}\) \cite{anr}. Li, Long and Liang ask when a pair
attaining this bound must be arithmetic \cite{lll}.
An earlier preprint by Zhang and Li classifies
distinct critical pairs \cite[Theorem~1.1 and Table~1]{zhangli}.
When \(\ell\ge3\), \(k\ge\ell+3\) and \(k+2\ell\le p+1\),
the classification gives common-endpoint progressions. Its one
exception at \((p,k,\ell)=(13,7,4)\) fails the last inequality.
Thus \(|A+B|=k+\ell-1\) throughout the range of
\cite[Conjecture~4.1]{lll}.
The endpoint theorems below also allow \(A=B\), a case outside
Zhang and Li's classification.

Write \(\R(B)=\{2b-c:b,c\in B\}\), including the diagonal \(b=c\).
A set is progression-free if \(a+c=2b\) within the set always
implies \(a=b\).

Under the size and restricted-sumset hypotheses below,
\(|A+B|=p-1\) forces \(B\) to be progression-free with
\(|\R(B)|\le 3\ell-1\) by Li, Long and Liang's defect argument
\cite[Theorem~4.8]{lll}.
Three arguments exceed this ceiling. For five points the ceiling is \(14\),
and the finite check and collision argument in Section~\ref{sec:five}
give at least \(16\) reflections. For \(\ell\ge5\), Sections~\ref{sec:integer}
and~\ref{sec:transfer} transfer the bound \(3\ell\) from the integers
when \(p>6^{\ell-1}\) or an order-three integer model is available.
Section~\ref{sec:uniform}
uses triangle removal to prove the same bound for every \(\ell\ge5\)
once \(p\) exceeds one absolute threshold.

\begin{theorem}\label{thm:five}
Let \(p\) be prime, and let \(B\subseteq\Fp\) be progression-free with
\(|B|=5\). Then \(|\R(B)|\ge16\). If \(p\ge19\), then
\(|\R(B)|\ge17\). Equality is attained in the first bound at \(p=17\)
and in the second at \(p=19\).
\end{theorem}

\begin{theorem}\label{thm:fiveendpoint}
Let \(p\) be prime and \(A,B\subseteq\Fp\), with \(|A|=k\) and
\(|B|=5\). If \(k+10\le p+1\) and \(|A\rsum B|=k+3\), then
\(|A+B|\ne p-1\).
\end{theorem}

\begin{theorem}\label{thm:endpoint}
Let \(p\) be prime, \(A,B\subseteq\Fp\), \(k=|A|\), and \(\ell=|B|\).
Suppose that \(\ell\ge5\), \(p>6^{\ell-1}\), \(k+2\ell\le p+1\), and
\(|A\rsum B|=k+\ell-2\). Then \(|A+B|\ne p-1\).
\end{theorem}

\paragraph{Endpoint reduction.}
Suppose \(|A+B|=p-1\), \(|A\rsum B|=k+\ell-2\), and
\(k+2\ell\le p+1\), with \(\ell\ge5\). In particular \(p\) is odd.
Each element of \(D=(A+B)\setminus(A\rsum B)\) has only diagonal
representations, so
\[
\ell\le p-1-(k+\ell-2)=|D|\le |A\cap B|\le\ell.
\]
Thus \(k+2\ell=p+1\), \(B\subseteq A\), and \(D=2\cdot B\).
If \(b,c\in B\) are distinct, then \(2b-c\notin A\), since otherwise
\((2b-c)+c\) gives an unequal-summand representation of \(2b\).
Consequently \(B\) is progression-free and
\[
|\R(B)|\le |B|+|\Fp\setminus A|=3\ell-1.
\]
This is the reduction of Li, Long and Liang \cite[Theorem~4.8]{lll}.
Theorem~\ref{thm:five} contradicts this upper bound when \(\ell=5\).
For the prime range of Theorem~\ref{thm:endpoint}, the contradiction
follows from Theorem~\ref{thm:prime} below.

\section{The five-point certificate}
\label{sec:five}

The off-diagonal set is \(\R^\circ(B)=\{2b-c:b,c\in B,\ b\ne c\}\).
Progression-freeness makes it disjoint from the diagonal \(B\), so
\(|\R(B)|=5+|\R^\circ(B)|\). An affine bijection
\(f(z)=uz+v\) preserves both progression-freeness and reflection
cardinality because \(f(2b-c)=2f(b)-f(c)\).

\paragraph{The primes below \(29\).}
Normalize any two distinct points to \(0,1\). Enumerate the sorted triples
\(2\le x<y<z<p\) and form \(B=\{0,1,x,y,z\}\). For each such set,
either \(\R^\circ(B)\) meets \(B\), or the direct count gives the
bounds in Table~\ref{tab:small}. The field of order two or three has fewer than
five elements, and the check finds no progression-free five-point set
at the remaining primes below \(17\).
\datatitle{tab:small}{Normalized five-sets below 29. Each witness attains the indicated minimum.}
\begin{center}
\begin{tabular}{crcl}
\(p\) & Admissible triples & \(\min|\R(B)|\) & Witness \\
\hline
17 & 20 & 16 & \(\{0,1,3,7,8\}\) \\
19 & 60 & 17 & \(\{0,1,3,4,9\}\) \\
23 & 220 & 17 & \(\{0,1,3,4,11\}\)
\end{tabular}
\end{center}
Here a triple is admissible when the whole five-set is progression-free.
Lean proves the lower bounds and checks the witnesses.
The script \texttt{check\_five\_points.py} reproduces the counts.
In each witness, the points \(0,1,3\) already give a repeated reflection
(Figure~\ref{fig:collision}).

\par\smallskip
\noindent\begin{minipage}{.50\linewidth}\centering
\setlength{\unitlength}{1pt}\small
\begin{picture}(208,61)
\PLbar{12}{25}{92}{1.5}{sea}
\PLbar{12}{49}{184}{1.5}{hot}
\PLbar{11.7}{20}{.6}{34}{sea}
\PLdot{12}{26}{sea}{4}\PLdot{58}{26}{sea}{6}\PLdot{104}{26}{sea}{4}
\PLdot{12}{50}{hot}{4}\PLdot{104}{50}{hot}{6}\PLdot{196}{50}{hot}{4}
\PLat{12}{10}{\(-1\)}\PLat{58}{10}{\(0\)}\PLat{104}{10}{\(1\)}\PLat{196}{10}{\(3\)}
\end{picture}
\end{minipage}\hfill
\begin{minipage}{.46\linewidth}
\PLpaint{hot}{\(2\cdot1-3=-1\)}\par
\PLpaint{sea}{\(2\cdot0-1=-1\)}\par
The point \(1\) changes roles from centre to argument. At \(p=17\) both
outputs are \(16\).
\end{minipage}
\figtitle{fig:collision}{A collision on three points. The larger dot bisects each segment.}

\paragraph{The primes at least \(29\).}
Suppose \(|\R^\circ(B)|<12\). The twenty ordered off-diagonal pairs
then give a collision \(2a-b=2c-d\) between distinct pairs.
Necessarily \(a\ne c\) and \(b\ne d\). In the overlap \(b=c\) of Figure~\ref{fig:collision}, normalizing
\((a,b)\) to \((0,1)\) sends \(d\) to \(3\). If \(d=a\), swap the
two pairs to get the same case. Both identifications simultaneously
would give \(3(a-b)=0\), which is impossible. In the remaining case
all four entries are distinct. Normalize \((c,a)\) to \((0,1)\).
The images of \(d,b\) then have the form \(x,x+2\).
It suffices to check the two ordered templates
\[
(0,1,3,x,y)\qquad\hbox{and}\qquad(0,1,x,x+2,y).
\]

For \(p\ge29\) every multiplier used below is invertible. In each template all twenty expressions \(2b-c\), \(b\ne c\), have
integer coefficient rows acting on \((1,x,y)\). The constant \(1\),
each difference of two points, and each midpoint equation on three
distinct points give rows whose evaluations must be nonzero. At a
branch of the certificate, select twelve off-diagonal expressions.
The assumed upper bound forces a collision between two of them.
The \(\binom{12}{2}=66\) children correspond to all such pairs, with the difference
row of the colliding pair added to the rows already known to vanish.
At a leaf, an integer linear combination of the accumulated rows equals
a positive integer multiple of a row required to be nonzero. The
multiplier divides \((28!)^3\), so it is nonzero in \(\Fp\). The
combination gives a contradiction.

The two certificate trees have \(454\) branches and \(29{,}512\) leaves
in total, counted before sharing identical subtrees. The search for
rows and multipliers is external to Lean. The checker verifies all row
identities and the coverage of each branch. Its soundness proof connects
the two trees to \(|\R^\circ(B)|\ge12\). This completes the proof of
Theorem~\ref{thm:five}.

\section{The integer expansion}
\label{sec:integer}

\paragraph{Ordered translates.} Let \(X\subseteq\Z\) be finite and progression-free, with \(|X|\ge5\).
For every finite \(Y\subseteq\Z\) with \(|Y|\ge2\),
\[
|X+Y|\ge |X|+|Y|+1.
\]
List \(Y\) as \(y_1<\cdots<y_m\) and put \(d=y_2-y_1\).
Pairs \(\{x,x+d\}\subseteq X\) are disjoint. An intersection of two
distinct pairs would give \(x,x+d,x+2d\) in \(X\). Thus the intersection
of \(X+y_1\) and \(X+y_2\) has at most \(\lfloor|X|/2\rfloor\) elements.
Their union has at least \(|X|+\lceil|X|/2\rceil\ge |X|+3\) elements.
For each \(i\ge3\), the point \(\max X+y_i\) exceeds every earlier
translate, so it adds at least one element.

\begin{theorem}\label{thm:integer}
If \(B\subseteq\Z\) is finite and progression-free and \(|B|\ge5\),
then \(|\R(B)|\ge3|B|\).
\end{theorem}

\begin{proof}
A translation or a nonzero integer dilation preserves the sizes at
issue and progression-freeness. Translate a point of \(B\) to zero
and divide by the greatest common divisor of the nonzero elements.
The resulting set meets both parity classes. For \(r=0,1\) put
\(B_r=\{c\in B:c\equiv r\pmod2\}\) and
\(Y_r=\{-(c-r)/2:c\in B_r\}\).

The reflections with \(c\in B_r\) form \(2\cdot(B+Y_r)-r\), where
\(2\cdot S=\{2s:s\in S\}\). The two sets have different parities,
so their sizes add. If \(|B_r|=1\), its contribution is
\(|B|=|B|+|B_r|-1\). If \(|B_r|\ge2\), the ordered-translate bound
gives at least \(|B|+|B_r|+1\). Both classes are nonempty and at least
one has size at least two. The combined contribution is at least
\(2|B|+|B_0|+|B_1|=3|B|\).
\end{proof}

\section{Transfer to the prime field}
\label{sec:transfer}

\paragraph{Small integer representatives.}
Since \(|2x-y|\le 2|x|+|y|\), representatives within \(p/6\) of zero
keep the reflections within \(p/2\), preventing collisions on reduction.
Let \(B\subseteq\Fp\) be nonempty, with \(|B|=\ell\), and let
\(p>6^{\ell-1}\). An affine image of \(B\) has integer representatives
\(X\subseteq\Z\) satisfying \(|x|<p/6\) for every \(x\in X\). The reduction
map is a bijection on the corresponding reflection sets. If \(B\)
is progression-free, then \(X\) is progression-free.
To choose the representatives, translate \(B\) so it contains zero and enumerate its nonzero
elements as \(b_1,\dots,b_{\ell-1}\). For \(j=0,\dots,6^{\ell-1}\),
take the vector of least nonnegative representatives of \(jb_i\).
Divide \([0,p)\) into six half-open intervals of length \(p/6\).
There are \(6^{\ell-1}\) possible boxes for these vectors, so two
vectors with indices \(j<j'\) lie in the same box. Their coordinate
differences represent \((j'-j)b_i\) and have absolute value less
than \(p/6\). The difference \(j'-j\) is nonzero in \(\Fp\), so this
dilation is invertible. Adjoin \(0\).

Every \(2x-y\) for \(x,y\in X\) lies strictly between \(-p/2\) and
\(p/2\). Reduction is injective there and so identifies the two reflection sets bijectively. Any nontrivial three-term
progression in \(X\) would reduce to one in the affine image of \(B\)
because reduction is injective on \(X\).

\begin{theorem}\label{thm:prime}
If \(p\) is prime and \(B\subseteq\Fp\) is progression-free with
\(\ell=|B|\ge5\) and \(p>6^{\ell-1}\), then \(|\R(B)|\ge3\ell\).
\end{theorem}

\begin{proof}
The integer representatives give
\(|\R(B)|=|\R(X)|\ge3|X|=3\ell\) by Theorem~\ref{thm:integer}.
\end{proof}

\paragraph{The order of a Freiman model.}
An integer Freiman model of order \(s\) is a bijection onto an integer
set that preserves and reflects every equality between two sums of
\(s\) terms, with repetitions allowed. A model of order three preserves
reflection cardinality since
\[
2a-b=2c-d\quad\Longleftrightarrow\quad a+a+d=c+c+b.
\]
Padding by the same term on both sides shows it also preserves
progression-freeness. Hence a progression-free set of at least five
points admitting such a model satisfies \(|\R(B)|\ge3|B|\) by
Theorem~\ref{thm:integer}. The endpoint reduction gives the corresponding
exclusion whenever \(B\) admits this model.

To see how order two can lose reflection information, send the ordered
residues \((0,1,3,10,24)\) in \(\mathbb F_{53}\) to
\((0,1,4,10,24)\) in \(\Z\). The fifteen unordered sums with
repetitions are distinct in both lists, so this is an order-two
isomorphism. But \(2\cdot0-1=2\cdot1-3\) in the first list and
\(2\cdot0-1\ne2\cdot1-4\) in the second.

\section{A uniform prime cutoff}
\label{sec:uniform}

\begin{theorem}\label{thm:uniform}
There is an absolute integer \(P\) such that for every prime \(p>P\)
and every progression-free \(B\subseteq\Fp\) with \(|B|\ge5\), one has
\(|\R(B)|\ge3|B|\).
\end{theorem}

\begin{proof}
Suppose \(p\) is odd, \(n=|B|>0\), and \(|\R(B)|\le3n\).
The Ruzsa triangle inequality with middle set \(2\cdot B\) gives
\[
|B-B|\,n\le|B-2\cdot B|\,|2\cdot B-B|=|\R(B)|^2\le9n^2.
\]
Use disjoint vertex classes \(-B\), \(B-B\), and \(\R(B)\). For
every \(t,b\in B\), put in the edges of the triangle
\[
(-t,\ b-t,\ 2b-t).
\]
Each edge determines \((t,b)\). For the edge between the first and
third classes this uses the invertibility of \(2\). Hence there are
\(n^2\) edge-disjoint triangles of this form. In any triangle with
vertices \((u,v,w)\) from the three classes, the edge labels
\(v-u\), \(w-v\), and \((w-u)/2\) belong to \(B\). The sum of the
first two is twice the third. Progression-freeness makes the labels
equal, so every triangle is one of those inserted.

Let \(N\) denote the number of vertices. Then \(n\le N\le13n\).
To destroy every triangle requires deletion of at least \(n^2\ge
N^2/169\) edges. In the triangle removal lemma, take \(\delta>0\)
such that being this far from triangle-free forces at least
\(\delta N^3\) triangles \cite{ruzzaszem,fox}. Consequently
\(\delta n^3\le n^2\). Put \(M=\lceil\delta^{-1}\rceil\), so
\(n\le M\). If \(p>6^M+2\) and the bound in
Theorem~\ref{thm:uniform} failed, this argument would yield
\(5\le n\le M\). Since \(p>6^{n-1}\), Theorem~\ref{thm:prime}
would supply the required contradiction.
\end{proof}

\begin{theorem}\label{thm:uniformendpoint}
There is an absolute integer \(P\) such that for every prime \(p>P\)
and \(A,B\subseteq\Fp\), with \(|A|=k\) and \(|B|=\ell\ge5\),
the conditions \(k+2\ell\le p+1\) and
\(|A\rsum B|=k+\ell-2\) imply \(|A+B|\ne p-1\).
\end{theorem}

\begin{proof}
The endpoint reduction gives \(|\R(B)|\le3\ell-1\), contrary to
Theorem~\ref{thm:uniform}.
\end{proof}

\section*{Related work}

The cardinality cutoff used in Theorem~\ref{thm:uniform} also follows
from earlier small-doubling theory. If \(|2\cdot B-B|\le3|B|\),
Pl\"unnecke's inequality applied with base set \(2\cdot B\) and
increment \(-B\) gives \(|B+B|\le9|B|\) \cite[Theorem~1.5]{petridis}.
Henriot's theorem then
bounds the size of a progression-free \(B\) absolutely
\cite[Theorem~3 of the preprint]{henriot}. Combining that cutoff
with the six-box transfer also gives a uniform prime threshold.
The triangle argument above gives a direct proof on vertex classes of
size \(O(|B|)\) and uses the available formal triangle removal lemma.

For general integer sets the classical bound for \(B+(-2)\cdot B\)
is \(3|B|-2\), which an arithmetic progression attains
\cite{plagne}. An alternative parity argument using Lev and Smeliansky's two-set estimate also gives the integer bound \cite[Theorem~6]{levsmeliansky}.
Fiz Pontiveros uses integer rectification for related prime-field dilate
bounds with an asymptotic error term \cite[Section~2]{pontiveros}.
Lev's rectification theorem gives order-three integer models for
five-point sets whenever \(p>3^4\) \cite[Theorem~1]{lev}.
The certificate gives the five-point lower bound directly for every
prime \(p\ge29\).

\paragraph{Attribution and scope.}
Versions 1.0.0 and 2.0.0 omitted Zhang and Li's preprint of
20 September 2026. Their classification also implies the broader
dichotomy in \cite[Conjecture~4.5]{lll}. In its interior range, the
progressions give \(|A+B|=k+\ell-1\). The exceptional orbit has
\(A+B=\mathbb F_{13}\), as direct addition shows. At \(k+\ell=p\),
Cauchy--Davenport gives \(|A+B|\in\{p-1,p\}\).

For this paper's gap-free endpoint, the defect argument forces
\(B\subseteq A\) and progression-freeness. Every applicable
distinct-set row of \cite[Table~1]{zhangli} contains a three-term progression in \(B\)
when \(\ell\ge5\). Equal sets fall outside the classification.
There \(p=3\ell-1\) excludes the five-point and explicit large-prime
cases. The reflection bounds cover the uniform-cutoff and model cases.
Priority for the sharp five-point reflection bounds remains undetermined.

\section*{Concluding remarks}
The three-point overlap in Figure~\ref{fig:collision} persists even at the
five-point minimum. Bounding the number of further collisions gives
a sharp result there. For larger sets the triangle argument instead
bounds the size of any possible exception, without determining the
least uniform prime cutoff.

\section*{Verification}

The accompanying Lean sources implement the affine normalization,
small-prime enumeration, certificate checker and soundness proof,
defect reduction, integer expansion, six-box transfer, and
tripartite-graph argument.
The paper uses greatest-common-divisor normalization for the parity
split. The Lean proof instead divides a single-parity set by two
and inducts on the radius of an integer interval containing it.
Both arguments preserve the required reflection cardinality.
The \href{https://github.com/troytsv/project-lemma/tree/sparse-critical-sumsets-v2.0.6/problems/004-sparse-critical-sumsets}{tagged source} includes the contracts, toolchain and
replay instructions. Use \texttt{make\_five\_certificate.py} for the search
and \texttt{check\_five\_certificate.py} to verify the trees in the source archive.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/sparse-critical-sumsets-v2.0.6}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation and set the verification requirements. AI systems in OpenAI Codex reviewed prior work, developed the proof, generated the certificates, wrote the Lean formalization and drafted the paper.

\clearpage
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}